\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=231mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\theoremstyle{remark}

\newcommand{\C}{\mathbb C}

\newcommand{\R}{\mathbb R}

\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the sixty-eighth paper in the series \emph{Complex Geometry of Integers}.}

\newcommand{\rank}{\operatorname{rank}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Rea}{\operatorname{Re}}

\newcommand{\tr}{\operatorname{tr}}

\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\mylink}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\allowdisplaybreaks[1]

\newcommand{\arsh}{\operatorname{arsinh}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\cD}{\mathcal D}

\hypersetup{pdftitle={CGI 68 — When Two Rank-One Updates Are Not Enough: A Sharp Transition in Matrix Square-Root Differences}}
\title[CGI 68 --- A sharp transition in square-root differences]{CGI 68 --- When Two Rank-One Updates Are Not Enough:\\ A Sharp Transition in Matrix Square-Root Differences}
\subjclass[2020]{Primary 47A63, 15A18. Secondary 41A46, 47B47, 65F60}
\keywords{Positive square roots, singular values, rank-one perturbations, Cauchy matrices, Kolmogorov widths}
\begin{document}
\begin{abstract}
Let \(A,B\) be positive semidefinite operators with \(\lVert A-B\rVert\le1\).
For \(\operatorname{rank}(A-B)\le1\), the largest possible \(n\)th
singular value \(C_n\) of \(\sqrt A-\sqrt B\) is asymptotic to
\(4\sqrt2\,n^{-1/4}\exp(-\pi\sqrt n)\).
We give a two-sided bound at every order and recover the maximizing
matrices from a strictly convex problem. For input rank at most
\(r\), the same maximum holds at all indices \(r(n-1)+1,\ldots,rn\)
through \(n=6\). For every \(n\ge7\), a positive rank-two update
gives a singular value of \(\sqrt A-\sqrt B\) at index \(2n-1\)
strictly larger than \(C_n\). The first such gain occurs at index \(13\).
The proof uses two explicit matrices, a finite
integer verification and an analytic estimate at large orders.
Replacing the identity by a contraction in both differences
strictly increases the rank-one optimum for every \(n\ge2\).
\end{abstract}
\maketitle

\noindent\textbf{A transition in dimension thirteen.}
Let \(A,B\ge0\) with \(\norm{A-B}\le1\). Write \(H=\sqrt A-\sqrt B\)
and let \(s_j(H)\) be its \(j\)th largest singular value.
For a change \(A-B\) of rank at most one, denote the largest
possible \(s_n(H)\) by \(C_n\). Two independent changes act on
orthogonal blocks. Their direct sum can have at most twelve
singular values above \(C_7\), since each block contributes at
most six. Maximizers of \(C_7\) and \(C_6\) on blocks of orders seven
and six attain \(s_{13}=C_7\) together.

A positive rank-two change in dimension \(13\) exceeds this bound.
Proposition~\ref{prop:78} and Table~\ref{tab:cert} give the matrices.
At the stated scaling,
\[
\begin{array}{@{}lr@{}}
\toprule
\text{Update} & s_{13}(H)\ \text{(rounded)}\\
\midrule
\text{Best direct sum of two rank-one updates} & 0.001266881348\\
\text{Coupled rank-two example of order }13 & 0.001266881533\\
\bottomrule
\end{array}
\]
The relative increase is about \(0.0000146\%\).
Theorem~\ref{thm:transition} shows that \(13\) is the first index
where coupling helps. The example gives a lower bound on the
rank-two maximum.

\medskip
\noindent\textbf{A million rows.}
Now take \(A,B\) of order \(10^6\) with \(\rank(A-B)\le1\).
How much rank suffices to approximate \(H\) to absolute error
\(0.001\) in operator norm? The best error at rank \(m\) is
\(s_{m+1}(H)\). By Theorem~\ref{thm:one} and Table~\ref{tab:small},
\[
 C_8\approx 0.000671241 < 0.001 < 0.001266881348\approx C_7 .
\]
Thus rank seven suffices for every such pair. Rank six can fail
even in dimension seven, and adjoining identical blocks to \(A\)
and \(B\) gives the same obstruction in dimension \(10^6\).
The approximant may depend on the pair.

\section{The three extremal problems}\label{sec:start}

A rank-one perturbation of a positive matrix can produce a full-rank
difference of square roots. We determine the minimum input norm for
a prescribed list of positive singular values of this difference
and ask how the optimum changes with the input rank and the choice
of intertwining operator.

Let \(A,B\) be bounded positive semidefinite operators on complex
Hilbert spaces, and let \(X\) map the space of \(B\) into that
of \(A\). Put
\begin{equation}\label{eq:basic}
 D=AX-XB,\qquad Y=\sqrt A\,X-X\sqrt B,\qquad
 \norm X\le1,\quad \norm D\le1,\quad \rank D\le r .
\end{equation}
The spaces and the upper spectral bounds may vary with the triple.
Polynomial approximation on a compact interval containing both
spectra shows that \(Y\) is compact, since the difference for
each monomial is a finite sum of terms \(A^k D B^l\).
Write \(s_j\) for the singular values in decreasing order, with
zeros appended. For integers \(r,n\ge1,\ 1\le p\le r\), define
\[
 j=r(n-1)+p,\qquad
 C_{r,n,p}=\sup_{X=I}s_j(Y),\qquad T_{r,n,p}=\sup_X s_j(Y)
\]
under \eqref{eq:basic}. In the first supremum the spaces coincide.
Use \(C_n=C_{1,n,1}\) and \(T_n=T_{1,n,1}\).

\begin{thm}[Rank one]\label{thm:one}
The value \(C_n\) is attained by an \(n\)-dimensional real
positive update, unique up to simultaneous unitary conjugation,
reversal and a summand with \(A=B\).
For every \(n\ge1\),
\begin{equation}\label{eq:pref}
 1<\frac{C_n}{4\sqrt2\,n^{-1/4}\exp(-\pi\sqrt n)}
       <\exp(3/\sqrt n).
\end{equation}
In particular the middle ratio tends to one.
\end{thm}

\begin{thm}[The rank transition]\label{thm:transition}
For \(1\le n\le6\) and every \(r,p\),
\begin{equation}\label{eq:low}
 C_{r,n,p}=C_n .
\end{equation}
For every \(n\ge7\),
\begin{equation}\label{eq:high}
 C_{2,n,1}>C_n,\qquad
 C_{r,n,p}>C_n\quad\text{if }1\le p\le\lfloor r/2\rfloor .
\end{equation}
Positive updates on spaces of order \(j\) suffice throughout.
The first two strict inequalities at rank two have certificates
of orders \(13\) and \(15\).
\end{thm}

\begin{thm}[Strict gain from contractions]\label{thm:X}
For every \(n\ge2\) one has \(T_n>C_n\), witnessed by real matrices
of order \(n\). Consequently \(T_{r,n,p}>C_n\) for every such
\(n,r,p\). For \(2\le n\le6\) this gives
\(T_{r,n,p}>C_{r,n,p}\). At \(n=1\) both optima are one.
\end{thm}

For example, \(C_2=0.1283128088\ldots\), whereas a two-dimensional
contraction gives \(s_2(Y)>0.1293020833\).
The comparison in \eqref{eq:high} concerns the index adjusted for
rank. Direct sums already give \(C_{r,n,p}\ge C_n\).
The strict inequality requires an interaction between input
directions. For \(n\ge7\), the two strict improvements over \(C_n\)
do not by themselves compare \(T_{r,n,p}\) and \(C_{r,n,p}\).

\subsection*{Related work}
Shmueli, Drineas and Avron \cite[Theorem 3]{SDA} give relative
singular-value decay estimates for low-rank updates of positive
definite square roots. Their bounds depend on spectral data and
use displacement structure of the type studied by Beckermann and
Townsend \cite{BT}. Here the operators can have zero eigenvalues
and there is no common upper spectral cutoff. We optimize an
absolute singular value under an input norm constraint.
Lazarevi\'c \cite[Theorem 1.1]{Laz} proves weak majorization for
fractional-power commutators. At rank one it controls the sum of
singular values. Our question fixes one index and allows the
remaining singular values to vary.

The compact-interval problem in \cite[Theorem 1.1]{CGI67}
imposes a common spectral interval and a rank constraint.
There the rank-one value repeats throughout every group for
the square root. Here we bound the input norm and allow the
spectral interval to vary. This change permits the strict
inequality in \eqref{eq:high}.

For a prescribed spectrum, the optimization in
Section~\ref{sec:cost} uses the alternating inverse of a Cauchy
matrix. Chen and Belabbas \cite[Theorem 1]{CB} established the
corresponding row-sum mechanism for the single-input controllability
Gramian of a symmetric system. We obtain a weighted Gramian by
solving a square-root inverse problem. Varying the spectrum gives
an interpolation identity which determines the leading constant
in \eqref{eq:pref} and enters both sides of the rank transition.

\subsection*{Structure of the proof}
Sections~\ref{sec:cost}--\ref{sec:energy} establish
Theorem~\ref{thm:one}. Section~\ref{sec:variation} constructs the
strict contraction gain. Sections~\ref{sec:high} and
\ref{sec:equality} treat arbitrary ranks and the equality cases
in \eqref{eq:low}. Sections~\ref{sec:witness}--\ref{sec:finite}
prove the strict part of Theorem~\ref{thm:transition}. The finite
checks use the accompanying data and two integer verifiers.

\section{The cost of a prescribed spectrum}\label{sec:cost}

Suppose \(X=I\) and the nonzero input difference has rank one.
After reversing \(A,B\) if necessary, write
\[
 A-B=uu^*,\quad P=\sqrt A,\quad Q=\sqrt B,\quad
 H=P-Q\ge0,\quad M=(P+Q)/2 .
\]
Positivity of \(H\) follows from operator monotonicity of the
square root. The inverse equations are
\begin{equation}\label{eq:inverse}
 HM+MH=uu^*,\qquad M\ge H/2 .
\end{equation}
We first allow the input norm to vary freely.

For \(h_1>\cdots>h_n>0\), put
\begin{equation}\label{eq:cost}
\begin{aligned}
 L_i&=\prod_{j\ne i}\frac{h_i+h_j}{\abs{h_i-h_j}},&
 K_{ij}&=\frac1{h_i+h_j},&
 G_{ij}&=\frac{2K_{ij}}{\sqrt{h_i h_j}},\\
 T_{ij}&=\frac{2(h_i h_j)^{3/2}L_i L_j}{h_i+h_j},&
 \mu_i&=\sum_j T_{ij},&
 \cD(h)&=\sum_i\mu_i .
\end{aligned}
\end{equation}

\begin{prop}\label{prop:inverse}
All positive eigenvalues of \(H\) are simple. If they include
\(h_1,\ldots,h_n\), the input norm is at least \(\cD(h)\).
Every cost at least \(\cD(h)\) is realized in order \(n\)
with exactly these eigenvalues. At minimum cost the nonzero
part is unique up to conjugation.
\end{prop}
\begin{proof}
Compress to the chosen spectral directions, retaining \(u\)
as notation for its projection. In the eigenbasis of \(H\),
\[
 M_{ij}=\frac{u_i\overline{u_j}}{h_i+h_j}.
\]
A positive eigenspace cannot have a vector orthogonal to \(u\),
since the quadratic form of \(M\) on it would vanish. This proves
simplicity and permits phases with every \(u_i>0\).
The Cauchy matrix \(K\) is the Gram matrix of independent exponentials
in \(L^2(0,\infty)\). Thus \(K,G\) are positive definite.
Congruence of \(2M\ge H\) by \(H^{-1/2}\), followed by inversion,
gives
\[
 \diag(u_i^2)\ge G^{-1}.
\]
With \(\sigma_i=(-1)^{i-1}\) and \(\Sigma=\diag(\sigma_i)\),
the Cauchy determinant formula applied to cofactors gives
\(\Sigma G^{-1}\Sigma=T\). In particular every entry of \(T\)
is strictly positive. Testing \(\diag(u_i^2)-T\) on the ones
vector proves the bound, and equality forces \(u_i^2=\mu_i\).
Conversely, \(\diag(\mu_i)-T\) is positive semidefinite with
one-dimensional kernel, since its form is
\(\sum_{i<j}T_{ij}\abs{z_i-z_j}^2\).
Increasing one diagonal entry preserves feasibility.
Now \eqref{eq:inverse} constructs \(P=M+H/2\), \(Q=M-H/2\)
and the two squares. At minimum cost the vector \(u\) has no
component outside the selected subspace. Equation~\eqref{eq:inverse}
forces the off-diagonal blocks of \(M\) to vanish because
\(H_{\rm rest}+h_i I\) is invertible. On the remainder
\(P^2=Q^2\), hence \(P=Q\).
\end{proof}

\subsection{Strict convexity}
The function \(\cD\) is homogeneous of degree two. Set
\begin{equation}\label{eq:min}
 d_n=\min_{h_1>\cdots>h_n=1}\cD(h),\qquad C_n=d_n^{-1/2}.
\end{equation}
Indeed, divide the first \(n\) positive output eigenvalues by the
last one and use Proposition~\ref{prop:inverse}. Conversely divide
the two reconstructed squares by \(d_n\). At \(n=1\) one has
\(d_1=C_1=1\).

For \(n\ge2\) write \(s_i=\log h_i\), \(s_n=0\), and regard
\(\cD\) also as a function of \(s\). At infinity \(T_{11}\ge h_1^2\)
is coercive, and a collision forces some \(L_i\) to diverge.
There is an interior minimizer. Along a line of direction \(v\)
in the ordered chamber, \(\ell_i=\log L_i\) satisfies
\begin{equation}\label{eq:ell}
 \ell_i'=-\sum_{j\ne i}\frac{v_i-v_j}{\sinh(s_i-s_j)},\qquad
 \ell_i''=\sum_{j\ne i}
 \frac{\cosh(s_i-s_j)(v_i-v_j)^2}{\sinh^2(s_i-s_j)}
 \ge\frac{(\ell_i')^2}{n-1}.
\end{equation}
Hence the second derivative of \(T_{ii}\) divided by \(T_{ii}\)
is at least
\(4(v_i+\ell_i')^2+2(\ell_i')^2/(n-1)\ge4v_i^2/(2n-1)\).
The off-diagonal terms are log-convex. In \(\log T_{ij}\) the
part involving the pair distance \(z=\abs{s_i-s_j}\), apart
from affine terms, is
\(\log\cosh(z/2)-2\log\sinh(z/2)\), which is convex.
The other distances contribute convex terms \(\log\coth(z/2)\).
Thus
\begin{equation}\label{eq:hess}
 \nabla^2\cD\ \ge\ \frac4{2n-1}\diag(T_{ii})
 \ \ge\ \frac4{2n-1} I
\end{equation}
on the free coordinates. This proves uniqueness.

In the sequel \(h\) denotes the minimizing nodes, \(d=d_n\),
and \(P,Q,H,u\) denote the data constructed from \(u_i=\sqrt{\mu_i}\)
and output \(H=\diag(h_i)\). We call them the standard data at cost
\(d\). At unit cost the two squares are \(P^2/d,Q^2/d\).
The strict inequalities \(C_{n-1}>C_n\) for \(n\ge2\) follow by
deleting the largest node. The remaining list still ends at one,
and every remaining \(L_i\) decreases.

\subsection{Stability at rank one}
Normalize \(s_n(H)=1\) and suppose the input norm is at most
\(d+\eps\). The compressions to the top \(n\) output directions,
with the phases used above, differ from the standard \(H,u,P,Q\)
by \(O_n(\sqrt\eps)\). In fact the compressed vector \(u_0\) and
the observed nodes \(h'\) satisfy
\[
 d\le\cD(h')\le\norm{u_0}^2\le d+\eps .
\]
Equation~\eqref{eq:hess} controls the log coordinates within
\(\sqrt{(2n-1)\eps/2}\). At the observed nodes let
\(Z=\diag(\abs{u_{0,i}}^2)-T\ge0\).
Then \(\norm{Z\mathbf1}^2\le(d+\eps)\eps\) by
\(Z\le\diag(\abs{u_{0,i}}^2)\) and the preceding inequalities.
Smoothness and strict positivity of the row sums give the bound
for \(u_0\), and the entry formula gives the bounds for \(P,Q\).

The complementary vector \(u_1\) has norm at most \(\sqrt\eps\).
Writing \(H_0,H_1\) for the restrictions, the connecting block of
\(M\) equals
\(\int_0^\infty \ee^{-tH_1}u_1u_0^*\ee^{-tH_0}\,\dd t\)
and has norm at most \(\norm{u_1}\norm{u_0}\).
The two compressed positive roots on the remainder have squared
difference in the sense \(P_1^2-Q_1^2=u_1u_1^*\) by
\eqref{eq:inverse}. Consequently
\(P_1\le(Q_1^2+\eps I)^{1/2}\le Q_1+\sqrt\eps I\).
These estimates require no common bound on the original spectra.
At \(n=1\) the observed node is fixed and the same reasoning applies
without \eqref{eq:hess}.

\section{The optimal rational interpolant}\label{sec:interp}

Put
\[
 S=\sum_i h_i,\qquad L=\log S,\qquad
 \omega_i=\sigma_i\sqrt{h_i},\qquad c=K^{-1}\omega .
\]
Then \(c_i\) has sign \(\sigma_i\). The formula for \(G^{-1}\)
gives \(d=\omega^*K^{-1}\omega/2\).
Use the rational functions
\begin{equation}\label{eq:F}
 B(z)=\prod_i\frac{z-h_i}{z+h_i},\qquad
 F(z)=\sum_i\frac{2h_i^{3/2}L_i}{z-h_i},\qquad
 R(z)=\sum_i\frac{c_i}{z+h_i}=B(z)F(z).
\end{equation}
Indeed the two expressions for \(R\) have the same denominator
and numerators of degree at most \(n-1\). At \(h_i\) both give
\(\omega_i\). The letter \(B\) with a scalar argument will always
denote the product in \eqref{eq:F}.

At arbitrary distinct positive nodes the quadratic form for the
cost has derivative
\begin{equation}\label{eq:stat}
 \partial_{h_i}\cD
 =c_i\left(\frac{\sigma_i}{2\sqrt{h_i}}-R'(h_i)\right).
\end{equation}
This follows by differentiating \(\omega^*K^{-1}\omega/2\), using
\(\dd(K^{-1})=-K^{-1}(\dd K)K^{-1}\) and both the row and the
column of \(K\) that vary. At the optimum we conclude
\(R'(h_i)=\sigma_i/(2\sqrt{h_i})\) for \(i<n\).
The last node is fixed and carries no stationarity condition.

\begin{lem}\label{lem:identity}
At the minimizing nodes,
\begin{equation}\label{eq:identity}
 z-R(z)^2=\frac{W(z)}{z-1} B(z)^2,\qquad
 W(z)=z^2+(4S-1)z+c_0,\qquad c_0=8S^2-4S.
\end{equation}
Furthermore, \(A_0=\sum_i2h_i^{3/2}L_i\) satisfies
\begin{equation}\label{eq:A0}
 A_0^2=\frac{32S^3+4\sum_i h_i^3}{3}-8S^2\le12S^3,\qquad
 \abs{W(\ii y)}^2=c_0^2+y^2+y^4.
\end{equation}
\end{lem}
\begin{proof}
The numerator of \(z-R^2\) over \(\prod_i(z+h_i)^2\) is monic
of degree \(2n+1\), with a zero at one and double zeros at all
\(h_i>1\). This gives \eqref{eq:identity} with a monic quadratic.
In the branch tending to zero at infinity compare the coefficients
of \(z^{-1},z^{-2},z^{-3}\) in
\[
 \log(1-R^2/z)=\log\frac{W(z)}{z(z-1)}+2\log B(z),\qquad
 2\log B(z)=-\frac{4S}z-\frac{4\sum_i h_i^3}{3z^3}+O(z^{-5}).
\]
The left side starts with \(-A_0^2/z^3\). The first two equations
give \(4S-1,c_0\), and the third gives the first identity in
\eqref{eq:A0}. The second follows from \((4S-1)^2-2c_0=1\).
\end{proof}

\begin{ex}[The first nontrivial order]\label{ex:two}
For \(n=2\) put \(h_1=x^2\), \(x>1\). Substitution gives
\[
 \cD=\frac{(x^2+1)(x^4-2x^3+4x^2-2x+1)}{(x-1)^2},
 \qquad
 \frac{\dd\cD}{\dd x}
 =\frac{4x(x^2-x+2)(x^3-2x^2+x-1)}{(x-1)^3}.
\]
The minimizer is the unique \(x>1\) with \(x(x-1)^2=1\).
Bisection and substitution give
\(0.1283128088165184100<C_2<0.1283128088165184101\).
In particular \(x>3/2\) and \(S>3\).
For \(n\ge3\) the latter bound follows immediately from the nodes.
\end{ex}

\section{Counting the nodes by a contour integral}\label{sec:contour}

In this and the next section use the scalar notation
\[
 T_0=\pi\sqrt n,\qquad u_0=\log2,\qquad
 v_0=5u_0/2,\qquad k=7u_0/2=\log(8\sqrt2).
\]
We shall prove for \(n\ge2\) the two estimates
\begin{equation}\label{eq:twoest}
 0<T_0^2-(L+k)^2<9,\qquad L<\frac{\pi d}{4S^2}<L+k.
\end{equation}
The first fixes the scale \(S\) to relative error \(O(n^{-1/2})\).
The second accounts for the power of \(n\) in \eqref{eq:pref}.

For \(x=\cosh t\), \(h=\cosh v\), \(t,v\ge0\), write
\(g(t)=\log\coth(t/2)\). The identity
\[
 \log\abs{\frac{x+h}{x-h}}=g(\abs{t-v})+g(t+v)
\]
and \(g(t)=2\sum_{l\ge1,\ l\ {\rm odd}}\ee^{-lt}/l\)
give an integral \(\pi^2/2\) over \(t\ge0\) for every \(h\ge1\).
Adding the contributions gives
\begin{equation}\label{eq:count}
 \int_0^\infty-\log\abs{B(\cosh t)}\,\dd t=\pi^2 n/2 .
\end{equation}

\begin{lem}[Contour shift]\label{lem:contour}
In the first quadrant let
\(\psi(z)=\sqrt{z-1}\,F(z)/\sqrt{W(z)}\), using the square roots
positive on the real axis above one and continued from above.
Then
\begin{equation}\label{eq:ij}
 \begin{aligned}
 \pi^2 n/2 &= I_0+J_1,\\
 I_0 &=\frac12\int_0^\infty\log
       \frac{W(\cosh t)}{\cosh t(\cosh t-1)}\,\dd t,\\
 J_1 &=\int_0^\infty\log\abs{1+\ii\psi(\ii\sinh t)}\,\dd t .
 \end{aligned}
\end{equation}
\end{lem}
\begin{proof}
Both roots of \(W\) have negative real part. By
\eqref{eq:identity},
\begin{equation}\label{eq:psi}
 1+\psi(z)^2=\frac{z(z-1)}{W(z)B(z)^2}.
\end{equation}
For \(x>1\) away from the nodes, \(\psi(x)\) is real and hence
\[
 -\log\abs{B(x)}=\tfrac12\log\frac{W(x)}{x(x-1)}
      +\log\abs{1+\ii\psi(x)} .
\]
We move the integral of the last term to the upper edge of the
half-strip \(w=t+\ii v,\ t>0,\ 0<v<\pi/2\), with \(z=\cosh w\).
This maps into the open first quadrant. The right side of
\eqref{eq:psi} has neither zeros nor poles there, so the analytic
functions \(1\pm\ii\psi\) are nonzero there. The half-strip is
simply connected.

On \(w=\ii v\), \(0<v<\pi/2\), one has \(0<z<1\),
\(F(z)<0\), and \(\sqrt{z-1}=\ii\sqrt{1-z}\).
Thus \(1+\ii\psi(z)>1\). Choose the logarithm real on this edge.
Its integral along this vertical segment has zero real part.
At \(z=0\), \eqref{eq:psi} and the sign give \(\psi(0)=-\ii\).
On the upper edge \(z=\ii y\) we have
\[
 \abs{1+\psi(\ii y)^2}=
 \frac{y\sqrt{1+y^2}}{\sqrt{c_0^2+y^2+y^4}}<1
 \qquad (y\ge0)
\]
by \eqref{eq:A0} and \(\abs{B(\ii y)}=1\).
Consequently \(\psi(\ii y)\) stays in the lower half-plane.
The values of \(1+\ii\psi\) stay in the right half-plane on this
edge. The chosen logarithm therefore tends to zero at its far
end. For fixed \(n\), \(\psi(z)=O_n(\abs z^{-3/2})\) uniformly
at infinity in the closed quadrant, so on the entire far vertical
edge the same branch tends uniformly to zero.

Each node \(h_i>1\) gives a simple pole in the \(w\)-coordinate.
At \(w=0\), \(F(\cosh w)\) has a double pole and
\(\sqrt{\cosh w-1}\) cancels one order. Detours of radius \(\rho\)
around the finitely many boundary singularities contribute
\(O_n(\rho\abs{\log\rho})\) to the logarithmic integral.
Cauchy's theorem and real parts now give \eqref{eq:ij}
from \eqref{eq:count}.
\end{proof}

\subsection{Uniform estimates on the two integrals}

Let \(H_0=\log(2\sqrt{c_0})\), \(x=\cosh t\). For \(n\ge2\),
\[
 1+c_0/x^2\le W(x)/x^2\le(1+\sqrt{c_0}/x)^2 .
\]
The term \(-\tfrac12\int_0^\infty\log(1-1/x)\,\dd t\)
equals \(3\pi^2/16\) by
\(1-1/x=(1-\ee^{-t})^2/(1+\ee^{-2t})\) and the logarithmic series.
On \(0<t<H_0\) the remaining integrand
\(\tfrac12\log(W(x)/x^2)\) is at least
\(H_0-t-\log(1+\ee^{-2t})\), and elsewhere it is nonnegative.
For the upper bound use \(\log(1+\ee^{H_0-t})\), whose excess
over \((H_0-t)_+\) integrates to at most \(\pi^2/6\).
Since \(\int_0^\infty\log(1+\ee^{-2t})\,\dd t=\pi^2/24\),
\begin{equation}\label{eq:I}
 \tfrac12 H_0^2+7\pi^2/48\le I_0
          \le\tfrac12 H_0^2+17\pi^2/48 .
\end{equation}
Also \(H_0=L+v_0+\tfrac12\log(1-1/(2S))\), so for \(S>3\)
\[
 0<\tfrac12((L+v_0)^2-H_0^2)
 \le (L+v_0)/(4S-2)<0.284 .
\]
The upper expression decreases on this range.

For \(J_1\), use \(y=\sinh t\).
The sign in Lemma~\ref{lem:contour} implies
\(\abs{1+\ii\psi}\ge1\), \(\abs{\psi-\ii}\ge1\).
Also \(\abs\psi\le\sqrt2\). Along this ray,
\[
 \big|\log\abs{1+\ii\psi}-u_0\big|
 \le\abs{\psi+\ii}\le\abs{1+\psi^2}\le y\sqrt{1+y^2}/c_0 .
\]
Up to \(y=S\) this costs at most \(S^2/(2c_0)\le1/8\)
after integration against \(\dd y/\sqrt{1+y^2}\).
From \(S\) to \(4S\) the length in \(t\) is at most \(\log4\).
For \(y\ge4S\), the bounds \(\abs{F(\ii y)}\le A_0/y\)
and \(\abs{W(\ii y)}\ge y^2\) give
\[
 0\le\log\abs{1+\ii\psi(\ii y)}
 \le2^{1/4}\sqrt{12}\,(S/y)^{3/2}.
\]
The cost beyond \(S\) is at most
\(\log(1+\sqrt2)\log4+2^{1/4}\sqrt{12}/12<1.6\).
Thus
\begin{equation}\label{eq:J}
 -1/8\le J_1-u_0\arsh S\le 1/8+1.6 .
\end{equation}
Finally \(0<\arsh S-L-u_0\le1/(4S^2)\), and
\[
 (L+v_0)^2/2+u_0(L+u_0)=(L+k)^2/2-2u_0^2 .
\]
By \eqref{eq:I} and \eqref{eq:J}, the difference
\(I_0+J_1-(L+k)^2/2\) lies between
\[
 7\pi^2/48-2u_0^2-0.284-1/8>0
 \quad\text{and}\quad
 17\pi^2/48-2u_0^2+u_0/4+1/8+1.6<9/2 .
\]
This proves the first inequality in \eqref{eq:twoest}.

\section{The leading constant and the rank needed for a tolerance}\label{sec:energy}

The Cauchy kernel identity
\[
 \frac1{2\pi}\int_{\R}
 \frac{\dd y}{(h_i+\ii y)(h_j-\ii y)}
 =\frac1{h_i+h_j}
\]
gives, by evenness and \(c^*Kc=2d\),
\begin{equation}\label{eq:energy}
 2\pi d=\int_0^\infty\abs{R(\ii y)}^2\,\dd y .
\end{equation}
By \eqref{eq:identity} and \(\abs{B(\ii y)}=1\),
\[
 \frac{\abs{W(\ii y)}}{\abs{\ii y-1}}
     =\sqrt{y^2+\frac{c_0^2}{1+y^2}},\qquad
 -y\le\abs{R(\ii y)}^2-\frac{c_0}{\sqrt{1+y^2}}\le2y .
\]
Integrate up to \(S\). On the remaining ray use
\(\abs{R(\ii y)}=\abs{F(\ii y)}\le A_0/y\) and
\eqref{eq:A0}, giving an integral at most \(12S^2\). It follows that
\[
 -1/16\le
 \frac{\pi d}{4S^2}-\left(1-\frac1{2S}\right)\arsh S
 \le13/8 .
\]
The term subtracted is bounded below by
\(L+u_0-(L+u_0)/(2S)\) and above by \(L+u_0\).
For the upper bound use \(\arsh S-L-u_0\le1/(4S^2)\).
Since \((L+u_0)/(2S)\le1/\ee\),
\(u_0>1/\ee+1/16\), and \(u_0+13/8<k\), we have proved
the second estimate in \eqref{eq:twoest}.

\begin{proof}[Completion of Theorem~\ref{thm:one}]
The existence and uniqueness assertions follow from
Section~\ref{sec:cost}. Write \(\Delta=T_0-L-k\) and let
\(\rho_n\) be the ratio in \eqref{eq:pref}. For \(n\ge2\),
\[
 \rho_n=\ee^\Delta\sqrt{\frac{T_0}{\pi d/(4S^2)}},
 \qquad 0<\Delta<\log\rho_n<\Delta+\tfrac12\log(T_0/L).
\]
For \(n\ge3\), \(T_0>5.44\), so
\(\Delta<9/(T_0+\sqrt{T_0^2-9})<5/T_0\) and \(L>T_0/3\).
Using \(\log x\le(x-1)/\sqrt x\) for \(x\ge1\), we obtain
\[
 T_0\log\rho_n <5+\tfrac{\sqrt3}{2}(k+5/5.44)<3\pi .
\]
For \(n=2\), \(\Delta<5.2/T_0\), \(L>\log3>1\),
\(T_0<4.445\), \(\log T_0<1.5\). Hence
\(T_0\log\rho_n<5.2+4.445\cdot 3/4<3\pi\).
At \(n=1\) use \(0<\pi-\log(4\sqrt2)<3\).
The rational checks of these numerical margins are supplied in
\texttt{margins.py}.
\end{proof}

At the positive unit-cost extremizer the trace of \(Y\) is
\(S/\sqrt d=(2n^{1/4})^{-1}(1+O(n^{-1/2}))\).
In particular this trace tends to zero even though the \(n\)th
singular value is maximal.

\begin{cor}\label{cor:tol}
For positive rank-one updates at unit input budget, let
\(m(\eps)\) be the smallest rank that permits approximation of
every square-root difference in operator norm to error \(\eps\),
using a separate approximant for each input. With
\(H_0=\log(4\sqrt{2\pi}/\eps)\), as \(\eps\downarrow0\),
\[
 m(\eps)=
 \frac{H_0^2-H_0\log H_0+\tfrac14(\log H_0)^2+
             \tfrac12\log H_0}{\pi^2}+O(1).
\]
\end{cor}
\begin{proof}
The worst error at rank \(m\) is \(C_{m+1}\).
By \eqref{eq:pref},
\(\log(4\sqrt{2\pi}/C_n)=T_0+\tfrac12\log T_0+O(1/T_0)\).
Consecutive values of \(\pi\sqrt n\) differ by \(O(1/T_0)\), so
at \(n=m(\eps)+1\) the right side equals \(H_0+O(1/T_0)\).
The derivative of \(x+\tfrac12\log x\) is at least one.
Substitution yields
\(T_0=H_0-\tfrac12\log H_0+(\log H_0)/(4H_0)+O(1/H_0)\).
Squaring gives the formula.
\end{proof}

\section{A strict gain from a contraction}\label{sec:variation}

We prove Theorem~\ref{thm:X} at rank one by perturbing the standard
data at cost \(d\) along a top eigendirection of \(P\). A quantitative
bound on the largest node will give the sign of the derivative.

\begin{lem}\label{lem:top}
For \(n\ge2\),
\[
 h_1>1+\sqrt2,\qquad d\ge(3+2\sqrt2)h_1^2 .
\]
\end{lem}
\begin{proof}
Write \(y_i=h_i/h_1\), \(z_i=y_i^{3/2}L_i/L_1\).
Cancel \(z-h_1\) in \eqref{eq:F} before taking the logarithmic
derivative of \(R\) at \(h_1\).
Since \(R'(h_1)/R(h_1)=1/(2h_1)\), we get
\[
 1=b+\sum_{i>1}\frac{z_i}{1-y_i},\qquad
 b=\sum_{i>1}\frac{2y_i}{1-y_i^2}\in(0,1).
\]
Let \(q\in(0,\sqrt2-1)\) solve \(2q/(1-q^2)=b\).
All \(y_i\) for \(i>1\) are at most \(q\), so \(h_1\ge1/q\)
and \(Z=\sum_{i>1} z_i\ge(1-q)(1-b)\).
The increasing concave function \(\arsh\) is subadditive on
the positive half-line. Hence
\[
 \log L_1=\sum_{i>1}\arsh\frac{2y_i}{1-y_i^2}
   \ge\arsh b=\log\frac{1+q}{1-q}.
\]
In \eqref{eq:cost} separate the terms with two, one or no index
equal to one, bounding the denominators in each group. This gives
\begin{align*}
 d/h_1^2&\ge L_1^2(1+4Z/(1+q)+Z^2/q)\\
 &\ge\left(\frac{1+q}{1-q}\right)^2
 \left(1+\frac{4(1-q)(1-b)}{1+q}
                +\frac{(1-q)^2(1-b)^2}{q}\right)\\
 &=q+3+1/q\ge3+2\sqrt2 .
\end{align*}
\end{proof}

\subsection{Boundary stationarity}
At the standard data \(P=(Q^2+uu^*)^{1/2}>0\), \(H=P-Q\ge I\).
Let \(e\) be a unit eigenvector of \(H\) for its simple bottom
eigenvalue one and \(E=ee^*\). Put
\[
 PZ+ZP=E,\qquad Z=\int_0^\infty\ee^{-tP}E\ee^{-tP}\,\dd t .
\]
The quantity \(\lambda_{\min}((Q^2+uu^*)^{1/2}-Q)/\norm u\)
is maximal here among \(n\)-dimensional \(Q\ge0\) and \(u\ne0\),
by homogeneity and \eqref{eq:min}. Differentiating the square
equation for \(P\) and taking the trace against \(Z\), the first
variation of the numerator is
\[
 2\Rea\ip{Zu}{\dot u}+\tr((QZ+ZQ-E)\dot Q).
\]
This uses differentiability at \(P^2>0\) even if \(Q\) has a kernel.
Variation in \(u\) is unrestricted. In \(Q\) we can vary forward in
every positive direction and both ways along \(Q\). It follows that
\begin{equation}\label{eq:KKT}
 Zu=u/(2d),\qquad W_0=E-QZ-ZQ\ge0,\qquad QW_0=W_0 Q=0.
\end{equation}
Indeed, the last equality follows from \(\tr(QW_0)=0\).
Subtraction also yields
\begin{equation}\label{eq:W0}
 W_0=HZ+ZH,\qquad u^*W_0u=u^*Hu/d .
\end{equation}
The positive boundary term is needed below.

\subsection{The top eigenvector}
Let \(a=\norm P\), \(Pv=av\), \(\norm v=1\).
Since \(H\ge I\), \(\norm Q\le a-1\).
With \(\gamma=v^*u\),
\[
 (a^2-Q^2)v=u\overline\gamma,\qquad
 \gamma\ne0,\qquad u^*(a^2-Q^2)^{-1}u=1 .
\]
Put \(g_\pm=u^*(Q\pm aI)^{-1}e\) and
\(l_\pm=u^*(Q\pm aI)^{-1}u\).
The two formulas for \(v^*e\), first using
\(v^*(aI-Q)e=v^*e\) and then the displayed eigenvector equation,
give
\[
 \frac{v^*e}{\gamma}=g_+=u^*(a^2-Q^2)^{-1}e,\qquad
 g_-=(1-2a)g_+,\quad l_-=l_+-2a .
\]
Sandwich \(E=QZ+ZQ+W_0\) between \((Q+aI)^{-1}\) and
\((Q-aI)^{-1}\) and test on \(u\).
The terms in \(aZ\) cancel. By \eqref{eq:KKT}--\eqref{eq:W0},
\[
 (1-2a)\abs{g_+}^2
 =\frac{l_++l_-}{2d}-\frac{u^*W_0u}{a^2}
 =\frac{l_+-a}{d}-\frac{u^*Hu}{da^2}.
\]
Equivalently,
\begin{equation}\label{eq:ratio}
 d\,\frac{\abs{v^*e}^2}{\abs{v^*u}^2}-\frac12
   =\frac{1/2-l_++u^*Hu/a^2}{2a-1}.
\end{equation}
Since \(l_+\ge d/(2a)\), \(u^*Hu\le d h_1\), it suffices for
a negative sign that
\begin{equation}\label{eq:neg}
 a-a^2/d>2h_1 .
\end{equation}
From \eqref{eq:inverse},
\(M=\int_0^\infty\ee^{-tH}uu^*\ee^{-tH}\,\dd t\).
Bounding its norm from above and testing on \(u/\sqrt d\) from
below gives
\[
 d/(2h_1)\le a\le(d+h_1)/2 .
\]
By concavity of \(x-x^2/d\) it suffices to check \eqref{eq:neg}
at the endpoints. With \(c_*=1+\sqrt2\),
Lemma~\ref{lem:top} bounds the values divided by \(h_1\) below
by \(c_*^2(1/2-1/(4c_*))>2\) and
\((c_*^3-1/c_*^3)/4>2\), respectively.

\begin{proof}[Proof of Theorem~\ref{thm:X}]
For \(n\ge2\), take \(X_t=I-tvv^*\), \(0\le t<1\).
Since \(X_t\) commutes with \(P\),
\[
 P^2X_t-X_tQ^2=X_tuu^*,\qquad PX_t-X_tQ=X_tH .
\]
Divide the two squares by \(d_t=\norm{X_tu}\norm u\).
The input now has norm one and rank one. The least eigenvalue
of \(HX_t^2H\) is simple at \(t=0\), so
\[
 \left.\frac{\dd}{\dd t}
     \log\frac{s_n(X_tH)}{\sqrt{d_t}}\right|_{t=0}
    =-\abs{v^*e}^2+\frac{\abs{v^*u}^2}{2d}>0
\]
by \eqref{eq:ratio} and \eqref{eq:neg}.
This gives the strict gain for small \(t>0\).
Take \(r\) copies for the bound at all \(p\).
For \(n=1\) the norm case of \cite[Theorem 1.1]{Laz} gives
\(\norm Y\le\sqrt{\norm X\norm D}\le1\).
For rectangular \(X\) use the off-diagonal corner in the direct
sum space. In arbitrary dimension one may restrict to the separable
reducing space generated by any test vector under all words in
the operators and their adjoints. Scalar blocks attain one.
The comparison through order six follows from \eqref{eq:low}.
\end{proof}

\begin{ex}[Two-dimensional witness]\label{ex:contract}
Take \(P=\diag(4,28)\), \(Q=\diag(0,23)\), \(u=(5,19)^t\),
\(v=(5,18)^t\), and \(X_{ij}=u_i v_j/(P_{ii}^2-Q_{jj}^2)\).
Then \(D=P^2X-XQ^2=uv^t\), \(\norm D^2=134714\), and
\[
 X=\begin{pmatrix}25/16&-10/57\\95/784&114/85\end{pmatrix},\qquad
 Y=PX-XQ=\begin{pmatrix}25/4&10/3\\95/28&114/17\end{pmatrix}.
\]
Use \(X/\norm X\) and multiply both squares by \(\norm X/\norm D\).
The resulting \(s_2\) lies in the open interval
\((0.129302083335164,0.129302083335165)\).
The value is \(s_2(Y)/\sqrt{\norm X\norm D}\). Computing the
two Gram traces and determinants and enclosing each discriminant
square root between consecutive multiples of \(10^{-32}\) gives
these bounds, as recorded in \texttt{counterexample.py}.
\end{ex}

\section{Higher ranks and a width bound}\label{sec:high}

\subsection{Reduction to a positive update of prescribed order}
For \(X=I\), first suppose \(D=A-B=UU^*\ge0\), with \(U\) having
at most \(r\) columns. Normalize the \(j\)th positive output
eigenvalue to one and compress \eqref{eq:inverse}, with \(UU^*\)
on the right, to the first \(j\) directions of \(H\).
Write \(x_i\ge1\) for their eigenvalues, allowing repetitions, and
\(u_i=U^*e_i\in\C^r\) with zero padding. At input cost at most
\(d_0\), the two constraints become
\begin{equation}\label{eq:gram}
 \left[\frac{2u_i^*u_l}{\sqrt{x_i x_l}(x_i+x_l)}\right]_{i,l=1}^j
      \ge I_j,\qquad \sum_{i=1}^j u_i u_i^*\le d_0 I_r.
\end{equation}
Conversely any such vectors and nodes give a positive update in
order \(j\). Use \(H=\diag(x_i)\), \(M_{il}=u_i^*u_l/(x_i+x_l)\).
The first inequality says \(M\ge H/2\), so both roots
\(P=M+H/2,\ Q=M-H/2\) are positive and the second bounds the
norm of \(P^2-Q^2\). For bounded \(d_0\) the diagonal gives
\(1\le x_i^2\le\norm{u_i}^2\le d_0\), so minimum cost is attained.

For a general self-adjoint \(D=A-B=D_+-D_-\), let
\begin{equation}\label{eq:split}
 L_0=(B+D_+)^{1/2}=(A+D_-)^{1/2},\qquad
 H_+=L_0-\sqrt B,\quad H_-=L_0-\sqrt A.
\end{equation}
Then \(H_\pm\ge0\) and \(Y=H_+-H_-\). At a given positive
threshold the positive and negative counts for \(Y\) are bounded
by the corresponding counts of \(H_+,H_-\) by the min--max
principle. This applies to both strict and inclusive thresholds.
Thus if \(s_j(Y)\) reaches a given level, one can select exactly
\(j\) directions in total from the two positive updates.
Compress and reconstruct each family as a positive update, using
the pair \((A+D_-,A)\) for the negative directions of \(Y\).
The direct sum has rank at most \(r\)
because \(r_++r_-=\rank D\), where \(r_\pm=\rank D_\pm\).
Its input norm does not increase. This proves the finite-order
assertion for all \(C_{r,n,p}\).

\subsection{An exponential curve}
For \(x\ge1\) let
\[
 w_x(t)=\sqrt{2/x}\,\ee^{-xt}\quad(t>0),\qquad
 \ip{w_x}{w_y}_{L^2}=\frac2{\sqrt{xy}(x+y)} .
\]
The first matrix of \eqref{eq:gram} is the Gram matrix of
\(w_{x_i}\otimes u_i\).
If \(V\) is an \((n-1)\)-dimensional scalar subspace and \(\Pi\)
its orthogonal projection, then the map
\(a\mapsto\sum_i a_i\Pi w_{x_i}\otimes u_i\)
has a kernel of dimension at least \(p\). On this kernel,
\begin{equation}\label{eq:width}
 \norm a^2\le
 \left\|\sum_i a_i(I-\Pi)w_{x_i}\otimes u_i\right\|^2
 \le d_0\sum_i\abs{a_i}^2\dist(w_{x_i},V)^2 .
\end{equation}
The second bound follows by applying \(e_i\mapsto u_i\), of norm
at most \(\sqrt{d_0}\), in the second factor. Thus
\(\sup_{x\ge1}\dist(w_x,V)\le1/\sqrt d\) would force \(d_0\ge d\).

With \(w_i=w_{h_i}\), define
\[
 \mathcal W=\operatorname{span}\{w_i\}_{i=1}^n,\qquad
 \phi=\frac1{\sqrt d}\sum_i(G^{-1}\sigma)_i w_i,\qquad
 V=\mathcal W\ominus\C\phi .
\]
Here \(\sigma=(\sigma_i)\). We have \(\norm\phi=1\) and
\(\ip{w_i}{\phi}=\sigma_i/\sqrt d\). This is the unique
subspace of dimension at most \(n-1\) meeting the proposed bound
on these \(n\) nodes. Indeed, for any other candidate \(V'\),
choose a unit vector \(\psi\in\mathcal W\) orthogonal to \(V'\).
Its inner products \(b_i\) with the nodes obey
\[
 1=b^*G^{-1}b\le \sum_{i,l}T_{il}\abs{b_i b_l}\le1 .
\]
Every \(T_{il}>0\). Equality forces \(b_i\) to have alternating
phases and common modulus \(1/\sqrt d\), hence \(\psi\) agrees
with \(\phi\) up to phase. The residual in this direction exhausts
the bound for each \(w_i\), so their projections onto \(\phi^\perp\)
belong to \(V'\), forcing \(V'=V\).

For any \(x\ge1\), the Cauchy determinant ratio for the added
node \(x\) gives
\(\dist(w_x,\mathcal W)^2=B(x)^2/x^2\).
Also \(\ip{w_x}{\phi}=R(x)/\sqrt{dx}\).
Consequently
\begin{equation}\label{eq:dist}
 \dist(w_x,V)^2=\frac{B(x)^2}{x^2}+\frac{R(x)^2}{d x}.
\end{equation}
Both terms enter the comparison. By \eqref{eq:identity}, for \(x>1\),
\begin{equation}\label{eq:cubic}
 \begin{aligned}
 1-d\,\dist(w_x,V)^2&=\frac{B(x)^2}{x^2(x-1)}J_0(x),\\
 J_0(x)&=xW(x)-d(x-1)=x^3+a_0x^2+b_0x+d,\\
 a_0&=4S-1,\qquad b_0=8S^2-4S-d .
 \end{aligned}
\end{equation}
At \(x=1\) equality holds by construction. For \(1\le n\le5\)
the coefficients are positive, by direct substitution for \(n=1\)
and Table~\ref{tab:small} otherwise. At \(n=6\),
\(4a_0d-b_0^2>0\). Hence for every \(n\le6\) the width bound
holds, strictly off the nodes. Equations~\eqref{eq:gram} and
\eqref{eq:width} give \(C_{r,n,p}\le C_n\) by homogeneity.
Taking \(r\) copies of the standard pair gives the reverse
inequality. In order exactly \(j\), use \(p\) copies of order \(n\)
and \(r-p\) copies of order \(n-1\), omitting empty blocks.

At \(n=7\) one has \(h_2<36<h_1\) and \(J_0(36)<0\).
Thus the unique subspace that works on the nodes fails at 36.
This observation alone concerns a scalar subspace approximation.
The matrix inequality in the opposite direction requires an
additional construction, given in Section~\ref{sec:witness}.

\section{Equality through the sixth group}\label{sec:equality}

\begin{prop}\label{prop:recovery}
Let \(1\le n\le6\). If \(s_{r(n-1)+p}(\sqrt A-\sqrt B)=C_n\)
at unit cost under \eqref{eq:basic} with \(X=I\), the pair has at
least \(p\) orthogonal reducing standard blocks of order \(n\),
each in either orientation. At \(p=r\) the full list of extremizers
consists of \(r\) such blocks and an arbitrary reducing part with
\(A=B\).
\end{prop}
\begin{proof}
Return to cost \(d\) and output threshold one. For a positive
update \(UU^*\), choose a kernel of dimension at least \(p\)
as in \eqref{eq:width}. Regard its elements \(a\) as vectors
in the whole original space by extending them by zero.
Equality and the strict bound off the nodes imply that \(a\)
is supported on the eigenspaces of \(H\) at \(h_i\). Write \(E_i\)
for their spectral projections and put
\[
 b=\sum_i\sigma_i E_i a,\qquad y=U^* b/\sqrt d .
\]
The residuals at the nodes are \(\sigma_i\phi/\sqrt d\).
Thus \eqref{eq:width} gives
\(\norm y=\norm b=\norm a\), which implies \(Uy=\sqrt d\, b\).
The vanishing projected part gives
\[
 \sum_i w_i\otimes U^*E_i a=\phi\otimes y .
\]
Since the \(w_i\) are independent and
\((G^{-1}\sigma)_i=\sigma_i\mu_i\), comparison of coefficients
gives \(U^*E_i U y=\mu_i y\).
Choose orthonormal \(y_l\) in the image of this isometry.
The vectors \(E_iUy_l/\sqrt{\mu_i}\) are orthonormal jointly
over \(i,l\), and \(UU^*\) acts on each block as \(uu^*\) with
\(u_i=\sqrt{\mu_i}\). Indeed \(Uy_l\) lies wholly in that block.
Equation~\eqref{eq:inverse} then forces every such block to reduce
\(M\), since \(H_{\rm rest}+h_i I\) is invertible. This recovers
the positive standard blocks.

For the signed case use \eqref{eq:split}. First consider the positive
spectral subspace of \(Y\) at threshold one, with dimension
\(r_+(n-1)+q\), \(q>0\). Apply the positive case to \(H_+\)
repeatedly, removing standard blocks until the remainder has at
most \((r_+-l)(n-1)\) eigenvalues at least one, where \(l\) blocks
have been removed. Each removal uses one positive input rank.
Intersect the given subspace of \(Y\) with the orthogonal
complement of those remaining directions and the \(l(n-1)\)
strictly larger directions of the standard blocks. At least \(q\)
dimensions remain. On this intersection
\(\ip{H_+v}{v}\le\norm v^2\) and \(\ip{Yv}{v}\ge\norm v^2\).
Thus \(H_-v=0\) and \(v\) belongs to the span of the bottom
vectors of the removed blocks.

If \(H_-v=0\), the positive operator
\(D_-=L_0H_-+H_-L_0-H_-^2\) has zero quadratic form on \(v\).
Hence \(D_-v=0\) and \(H_-L_0v=0\).
By induction \(H_-\) kills the cyclic subspace generated by \(v\)
under \(L_0\). The bottom vector \(e\) in a standard block is
cyclic for \(P\). Indeed the range of \(Z\) from
\eqref{eq:KKT} lies in its cyclic subspace, so \(Zu=u/(2d)\)
puts \(u\) in that subspace. A nonzero orthogonal complement would
reduce \(P^2\) and \(Q^2=P^2-uu^*\), on which the two roots
would agree, contrary to \(H\ge I\).
Here \(L_0=P\) on each removed block. A change of basis in the
multiplicity space therefore recovers \(q\) standard blocks on
which \(H_-\) vanishes and the original pair acts as claimed.

Interchanging \(A,B\) handles the negative directions. The
positive parts of the two excess counts over \(r_\pm(n-1)\)
sum to at least \(p\). The recovered blocks are orthogonal,
since they lie in opposite strict sign spaces of \(Y\).
At \(p=r\) all input rank is used and the remainder has \(A=B\).
Conversely these direct sums attain equality.
\end{proof}

\section{The first strict change with rank}\label{sec:witness}

We give two explicit rank-two updates, followed by a construction
for all higher orders. The common unit throughout this section is
a smallest output singular value equal to one.

\begin{prop}[Two rational certificates]\label{prop:78}
There are real positive updates with rank two in dimensions \(13\)
and \(15\) for which the least output eigenvalue is one and the
input norm is strictly below \(623057.3\) and \(2219100\),
respectively. In particular
\[
 C_{2,7,1}>C_7,\qquad C_{2,8,1}>C_8 .
\]
\end{prop}

\begin{proof}
In Table~\ref{tab:cert} read a row as integers \((a_i,b_i,c_i)\).
Set \(x_i=a_i/10^7\) and \(v_i=(b_i,c_i)^t/10^{10}\).
Use \(D_0=6230573/10\) for the first table and \(D_0=2219100\)
for the second. Both
\begin{equation}\label{eq:cert}
 I_2-\sum_i x_i v_i v_i^t,\qquad
 \left[\frac{2D_0 v_i^t v_j}{x_i+x_j}\right]_{ij}-I
\end{equation}
are positive definite. We specify the complete arithmetic test.
For either symmetric matrix \(Z\), take its first entry \(z\)
and replace the matrix by
\(Z_{2:,2:}-Z_{2:,1}Z_{1,2:}/z\), continuing to the empty matrix.
In the given order the pivots have the following strict lower bounds.
\[
 \begin{array}{c|cc}
 \text{order}&\text{first matrix}&\text{second matrix}\\ \hline
 13 &9\cdot10^{-8} & 1/50\\
 15 &39\cdot10^{-6}& 9/20
 \end{array}
\]
These are rational operations. The supplementary programs also
check the signs by clearing denominators and computing the leading
principal minors over the integers.

Take \(H=\diag(x_i)\) and \(U\) with rows
\(\sqrt{D_0x_i}\,v_i^t\). The input \(UU^t\) has rank two by the
first and last rows. Its norm is less than \(D_0\) by the first
matrix in \eqref{eq:cert}. For \(M_{ij}=(UU^t)_{ij}/(x_i+x_j)\)
the second matrix is \(2H^{-1/2}MH^{-1/2}-I\).
Thus \(P=M+H/2\) and \(Q=M-H/2\) are positive definite and
\(P^2-Q^2=UU^t\). Since \(\min_i x_i=1\), scaling both squares
by \(1/D_0\) gives \(s_{2n-1}=1/\sqrt{D_0}\) for \(n=7,8\).
The cost bounds of Section~\ref{sec:finite} give
\(d_7>623057.48\) and \(d_8>2219439\), as required.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Integer data for \eqref{eq:cert}. The two lists are independent.}
\label{tab:cert}
\small
\setlength{\tabcolsep}{4.0pt}
\begin{tabular}{rrr@{\qquad}rrr}
\toprule
\multicolumn{3}{c}{Order \(13\)}&\multicolumn{3}{c}{Order \(15\)}\\
\cmidrule(lr){1-3}\cmidrule(lr){4-6}
\(a_i\)&\(b_i\)&\(c_i\)&\(a_i\)&\(b_i\)&\(c_i\)\\
\midrule
2007422743&408960288&-7031536&3645921053&292012156&-26127519\\
353863844&709165067&-40289327&642607900&506403136&-133909805\\
112128318&1100657253&68413971&203368060&786450611&222968784\\
44867830&1594755112&45743457&80778431&1143656276&152744758\\
21201259&2176593682&44142287&36935397&1585770959&149194121\\
12321562&2728067343&43969613&19199356&2091577172&152564526\\
10000000&2102547051&30995913&11969932&2553658193&152523222\\
729148500&0&336686659&10000000&1946984055&107548149\\
195476600&0&2052799655&1300950000&0&250912789\\
73094800&0&866041052&348590000&0&1473581623\\
29781000&0&838104045&131010000&0&724829009\\
13555940&0&917571424&54430000&0&742584011\\
10000000&0&713250778&23990000&0&830388331\\
&&&12710000&0&983051539\\
&&&10000000&0&759818434\\
\bottomrule
\end{tabular}
\end{table}

\section{Turning a scalar residual into a rank-two gain}\label{sec:coupling}

We now give a sufficient condition for \(C_{2,n,1}>C_n\).
All spaces in the construction may be taken real. If \(w\) is
a Hilbert space vector, write \(w w^*\) for its outer product.
Keep the optimal nodes \(h_i\) and write \(w_i=w_{h_i}\),
\(t=1/d\), \(\alpha_i=\mu_i/d\).
The operator
\[
 T_1=\sum_{i=1}^n \alpha_i w_i w_i^*
\]
has on \(\mathcal W\) a simple smallest eigenvalue \(t\) with
unit eigenvector \(\phi\).
Indeed the equivalent Gram matrix on the coefficient space is
\(\diag(\sqrt{\alpha_i})G\diag(\sqrt{\alpha_i})\).
The diagonal majorant and its connected Laplacian in
Section~\ref{sec:cost} give the bound and simplicity, while
\(\ip{w_i}{\phi}=\sigma_i/\sqrt d\) gives the eigenvector.
Write \(V=\mathcal W\ominus\R\phi\) and let \(P_\perp\) denote
orthogonal projection onto \(V^\perp\).

\begin{lem}[Coupling two scalar families]\label{lem:coupling}
Suppose \(y_l\ge1\) and \(p_l>0\), \(1\le l\le n-1\), with
\(\sum_l p_l=1\). Put \(T_2=\sum_l p_l w_{y_l}w_{y_l}^*\).
Assume that \(T_2\) has \(n-1\) eigenvalues strictly above \(t\) and
\begin{equation}\label{eq:proj}
 \norm{P_\perp T_2 P_\perp}>t .
\end{equation}
Then \(C_{2,n,1}>C_n\).
\end{lem}

\begin{proof}
Work in the finite span of the two scalar families.
The matrix \(D_2=T_2-tI\) is invertible with positive index \(n-1\).
There exists a vector \(u\in V\) with \(u^*D_2^{-1}u<0\).
Indeed, by \eqref{eq:proj} a positive vector for the form \(D_2\)
lies in \(V^\perp\). The space \(D_2^{-1}V\) is orthogonal to it
for this form. Its dimension is \(n-1\), whereas the form on
the orthogonal complement of the positive vector is nondegenerate
with positive index \(n-2\). Any nonnegative subspace there has
dimension at most \(n-2\).

There are real \(b_i\) with
\[
 K=\sum_i b_i w_iw_i^*,\qquad K\phi=u,\qquad \sum_i b_i=0 .
\]
Indeed \(w_i\) form a basis of \(\mathcal W\), their inner products
with \(\phi\) are all nonzero, and
\(\phi^*K\phi=t\sum_i b_i\).
Set \(c=\sum_i b_i^2/\alpha_i\). At the \(n\) old and \(n-1\)
new nodes, use respectively the vectors
\[
 u_i=\begin{pmatrix}\sqrt{\alpha_i}\\ s b_i/\sqrt{\alpha_i}\end{pmatrix},\qquad
 v_l=\begin{pmatrix}0\\ \sqrt{(1-cs^2)p_l}\end{pmatrix} .
\]
Their outer products sum to \(I_2\). The \(2n-1\) columns
\(w_i\otimes u_i,\ w_{y_l}\otimes v_l\) have frame operator
\[
 \mathcal T_s=
 \begin{pmatrix}
   T_1&sK\\
   sK&T_2+s^2\big(\sum_i b_i^2 w_iw_i^*/\alpha_i-cT_2\big)
 \end{pmatrix}.
\]
The lower diagonal block of \(\mathcal T_s-tI\) retains positive
index \(n-1\) for small \(s\). Its Schur complement, compressed to
\(\mathcal W\), is
\(T_1-tI-s^2 K D_2^{-1}K+O(s^4)\).
It is strictly positive for all sufficiently small \(s\ne0\).
On \(V\) there is a fixed gap, on \(\phi\) the quadratic coefficient
is \(-u^*D_2^{-1}u>0\), and the off-diagonal contribution to the
one-dimensional Schur complement is \(O(s^4)\).
Consequently \(\mathcal T_s\) has at least \(2n-1\) eigenvalues
strictly above \(t\). There are exactly \(2n-1\) columns, so their
Gram matrix is strictly above \(tI\).
Scaling the vectors by \(\sqrt{d'}\) with \(d'<d\) sufficiently
close to \(d\) gives the Gram condition \eqref{eq:gram} at cost
\(d'\). This proves the claim.
\end{proof}

\subsection{A test using only the original optimal nodes}

Write \(s_i=\log h_i\) and define
\[
 K_0(s)=\frac1{\cosh(s/2)},\qquad
 C_{ij}=K_0(s_i-s_j)=\frac{2\sqrt{h_i h_j}}{h_i+h_j},
\]
\[
 g_i=\frac{h_iW(h_i)}{h_i-1}
    =h_i^2+4Sh_i+\frac{8S^2 h_i}{h_i-1}\quad (i<n).
\]
Here \(W\) is the quadratic in \eqref{eq:identity}.
Let \(I_0\) be the set of indices after deleting one of the \(n\)
nodes and let \(T'\) be the sign-corrected inverse Gram matrix
for the remaining nodes in their inherited order.
If the omitted index is \(k\), then
\begin{equation}\label{eq:omit}
 T'_{ij}=T_{ij}\frac{\abs{h_i-h_k}}{h_i+h_k}
                       \frac{\abs{h_j-h_k}}{h_j+h_k},
 \qquad i,j\in I_0 .
\end{equation}

\begin{prop}[A scalar sufficient condition]\label{prop:scalar-test}
Let \(\sum_{i\in I_0}p_i=1\) with \(p_i>0\).
Suppose
\begin{equation}\label{eq:feas}
 d\,\diag(p_i)-T'>0 .
\end{equation}
If a real vector \(a\) supported on \(I_0\), with \(a_n=0\),
satisfies
\begin{equation}\label{eq:criterion}
 d\,a^t C a>\sum_{i\in I_0,\ i<n}g_i a_i^2/p_i ,
\end{equation}
then \(C_{2,n,1}>C_n\).
\end{prop}

\begin{proof}
The first condition says that the \(n-1\) nonzero eigenvalues of
\(\sum_{i\in I_0}p_i w_iw_i^*\) exceed \(t\), by inversion.
It persists for sufficiently small displacements of the nodes.
For \(x,y\ge1\) one has
\begin{equation}\label{eq:cross}
 d\ip{P_\perp w_x}{P_\perp w_y}
  =r(x)r(y)+d\,\frac{B(x)}x\frac{B(y)}y K_0(\log x-\log y),
 \qquad r(x)=R(x)/\sqrt{x}.
\end{equation}
Indeed, projecting off a single exponential \(w_h\) replaces its
kernel \(\ip{w_x}{w_y}\) by that kernel times
\((x-h)(y-h)/((x+h)(y+h))\), by direct subtraction.
Iterating the projection on the successive residual vectors
supplies \(B(x)B(y)\). Restoring the direction \(\phi\) gives
\eqref{eq:cross}.

For each retained \(i<n\), take \(y_i\) near \(h_i\) so that
\(B(y_i)/y_i=\sigma_i \tau a_i/p_i\).
Such nodes exist for small real \(\tau\) by the simple zeros of
\(B\). Keep \(y_n=1\) if present. By \eqref{eq:identity},
\[
 \sigma_i r(y_i)=1-\frac{\tau^2 g_i a_i^2}{2p_i^2}+O(\tau^3)
 \quad (i<n).
\]
The endpoint contributes exactly one after multiplication by its
sign. Test the \(d\)-scaled Gram matrix of
\(\sqrt{p_i}P_\perp w_{y_i}\) on the unit vector with entries
\(\sigma_i\sqrt{p_i}\). Equation~\eqref{eq:cross} gives
\[
 1+\tau^2\left(d\,a^tCa-
    \sum_{i\in I_0,\ i<n}g_i a_i^2/p_i\right)+O(\tau^3).
\]
The strict sign yields \eqref{eq:proj}, and
Lemma~\ref{lem:coupling} applies.
\end{proof}

\section{The rank-two construction at large orders}\label{sec:large}

Here we prove \eqref{eq:feas} and \eqref{eq:criterion} analytically
for \(n\ge196\). The main estimate is an energy inequality for
the kernel \(K_0\) in logarithmic coordinates.

\begin{lem}\label{lem:fourier}
For real \(s_i\), positive \(z_i\) and an \(M\)-Lipschitz
function \(f\colon\R\to\R\),
\[
 \frac12\sum_{i,j}z_i z_j K_0(s_i-s_j)(f(s_i)-f(s_j))^2
 \le \frac{\pi^2 M^2}{2}\sum_{i,j} z_i z_j K_0(s_i-s_j).
\]
\end{lem}
\begin{proof}
The Fourier transform with phase \(\ee^{-\ii\xi s}\) is
\(\widehat K_0(\xi)=2\pi/\cosh(\pi\xi)\), by \(u=\ee^s\)
and the beta integral. The transform of
\((\pi^2-s^2)K_0(s)\) is
\(\pi^2\widehat K_0+\widehat K_0''\), which is nonnegative
since it equals \(2\pi^2\widehat K_0\tanh^2(\pi\xi)\).
Fourier inversion against
\(\abs{\sum_i z_i\ee^{\ii s_i\xi}}^2\) gives the result after
using the Lipschitz bound.
\end{proof}

Set \(z_i=h_i L_i\) and \(b(s)=\sum_i z_i K_0(s-s_i)\),
\(b_i=b(s_i)\). Then \(T_{ij}=z_i C_{ij}z_j\),
\(\mu_i=z_i b_i\), and \(b(\log x)=-\sqrt{x}\,F(-x)\)
in the notation of \eqref{eq:F}. The identity \eqref{eq:identity}
and \(B(-x)=1/B(x)\) yield
\begin{equation}\label{eq:bs}
 b(\log x)^2=\frac{8S^2x}{x+1}-4Sx+x^2(1-B(x)^2).
\end{equation}
At a node the last factor is one. In particular \(b_n=2S-1\),
and \(b(\log x)\le\sqrt8 S\) for \(1\le x\le S\).

Omit the last node. The inverse Gram formula for a principal
submatrix, or \eqref{eq:omit}, gives
\begin{equation}\label{eq:rows}
 T'_{ij}=z_i z_j(C_{ij}-C_{in}C_{nj}),\qquad
 \mu_i'=\sum_{j<n}T'_{ij}=z_i(b_i-C_{in}b_n),\quad
 \sum_{i<n}\mu_i'=d-b_n^2 .
\end{equation}
The budget \(b_n^2\) released by this omission will be allocated to
a central interval of nodes.

\begin{prop}\label{prop:large}
If \(L=\log S\ge41\), then \(C_{2,n,1}>C_n\).
\end{prop}
\begin{proof}
Put
\[
 s_0=(L+3)/2,\qquad m_0=(L-15)/2,\qquad
 \mathcal I=\{i:\abs{s_i-s_0}\le5\}.
\]
Let \(f\) be one on \([s_0-5,s_0+5]\), zero outside \([4,L-1]\)
and affine on the two intervening intervals. It is
\(1/m_0\)-Lipschitz. We test \eqref{eq:criterion} with
\(a_i=z_i f_i\), \(f_i=f(s_i)\).
Lemma~\ref{lem:fourier} gives
\begin{equation}\label{eq:lowerquad}
 a^t C a\ge\sum_i\mu_i f_i^2-\pi^2 d/(2m_0^2).
\end{equation}

\emph{Cost before redistribution.}
For \(4\le s_i\le L-1\) put \(x=h_i\),
\(\lambda_i=C_{in}b_n/b_i\). From \eqref{eq:bs},
\[
 \frac{b_i^2}{8S^2}\ge1-\ee^{-4}-\tfrac12\ee^{-1}>0.797,
 \quad
 0\le\lambda_i\le1.59\,\ee^{-s_i/2}<0.216,\quad
 \frac{g_i-b_i^2}{8S^2}\le 2.001\,\ee^{-s_i}+\frac{x}{S}.
\]
For the last inequality the first two terms in the exact difference
are \(1/(x-1)+1/(x+1)\). Consequently
\[
 \frac{g_i}{b_i^2(1-\lambda_i)}-1
 \le 2.6\,\ee^{-s_i/2}+1.7\,\ee^{s_i-L}.
\]
Since \(m_0 f_i\le \min(s_i-4,L-1-s_i)\) on this interval,
taking the maxima of \(u^2\ee^{-u/2}\) and \(u^2\ee^{-u}\)
over \(u\ge0\) gives
\[
 \sum_{i<n}\frac{g_i a_i^2}{\mu_i'}
 \le \sum_i\mu_i f_i^2+
 (2.6\cdot16\ee^{-4}+1.7\cdot4\ee^{-3})\,d/m_0^2 .
\]
By \eqref{eq:lowerquad} and \eqref{eq:twoest} the possible shortfall
is bounded by
\begin{equation}\label{eq:short}
 \sum_{i<n}\frac{g_i a_i^2}{\mu_i'}-a^t C a
 \le 6.1\,d/m_0^2
 <\frac{24.4(L+k)}{\pi m_0^2}S^2<2.1 S^2 .
\end{equation}
The last coefficient decreases for \(L\ge41\).

\emph{Mass of the central interval.}
There \(17\le s_i\le L-14\), so \eqref{eq:bs} gives
\(b_i>2.82S\), also \(b(s_0)>2.82S\).
For a point lying beyond either end, its contribution to
\(b(s_0)\) is bounded by \(2\ee^{-5/2}\) times its contribution
at that nearer end. This follows by taking the ratio of the two
hyperbolic cosines. Hence
\[
 \sum_{i\in\mathcal I}z_i
 \ge b(s_0)-2\ee^{-5/2}\big(b(s_0-5)+b(s_0+5)\big)
 >(2.82-4\ee^{-5/2}\sqrt8)S .
\]
On the same interval \(\lambda_i<0.001\). Thus
\(M_0=\sum_{i\in\mathcal I}\mu_i'>5.2S^2\).

\emph{Redistribution.}
Set
\[
 d p_i=\mu_i'\left(1+\frac{b_n^2}{M_0}
                         \mathbf1_{\mathcal I}(i)\right),\qquad i<n .
\]
These positive probabilities sum to one by \eqref{eq:rows}.
The matrix \(\diag(\mu_i')-T'\) is a connected weighted Laplacian.
The additional positive diagonal on the nonempty central interval
makes \eqref{eq:feas} strict. Moreover \(g_i\ge b_i^2\) for \(i<n\),
and \(f_i=1\) on \(\mathcal I\). The decrease of the first sum in
\eqref{eq:short} when \(\mu_i'\) is replaced by \(d p_i\) is at least
\[
 \frac{b_n^2}{M_0+b_n^2}\sum_{i\in\mathcal I}\frac{g_i z_i^2}{\mu_i'}
 \ge\frac{b_n^2 M_0}{M_0+b_n^2}>2.25 S^2 ,
\]
where \(b_n^2>3.99 S^2\). This exceeds the shortfall and proves
\eqref{eq:criterion}. Proposition~\ref{prop:scalar-test} applies.
\end{proof}

For \(n\ge196\), \eqref{eq:twoest} gives
\(L>\sqrt{196\pi^2-9}-k>41\).
This completes the large-order argument.

\section{Finite verification}\label{sec:finite}

This section specifies the finite part of the proof. All inequalities
used for the rank threshold are certified with integer or rational
arithmetic. The seed search and the quadrature diagnostics play
no role in the verification.

\subsection{Orders two through eight}

At a rational trial point \(h_i=t_i^2\) with \(t_n=1\), all
entries of \(T\) are rational. In coordinates \(s_i=\log h_i\),
differentiate the explicit formula for the cost to obtain
\begin{equation}\label{eq:grad}
 \partial_{s_i}\mathcal D=
 \sum_j\frac{h_i+3h_j}{h_i+h_j}T_{ij}
 -\sum_{j\ne i}\frac{4h_i h_j}{h_i^2-h_j^2}(\mu_i+\mu_j).
\end{equation}
Let \(a\) be the sum of the absolute values of these derivatives
for \(i<n\). Strong convexity with \(\kappa=4/(2n-1)\) gives
\begin{equation}\label{eq:smallcert}
 \norm{s-s_*}_2\le a/\kappa,\qquad
 \mathcal D-a^2/(2\kappa)\le d_n\le\mathcal D .
\end{equation}
Indeed the gradient vanishes at the minimizer in the free
coordinates. Strong monotonicity of the gradient gives the first
bound and minimizing the tangent quadratic gives the second.

The program \texttt{certificate.py} supplies the rational \(t_i\)
for \(2\le n\le7\). In each row \(a<10^{-40}\). With
\(u=a/\kappa\), multiply \(h_i\) by \(1-u\) and by \(1/(1-u)\)
for lower and upper bounds on the true nodes. Using
\eqref{eq:smallcert} for \(d_n\) then gives the bounds in
Table~\ref{tab:small}. For \(n=8\) the first record of the
supplementary data supplies \(t_i\), with the check described
below. A separate computation using \(K^{-1}\omega\) checks
the costs at all seven orders by the derivative formula
\eqref{eq:stat}.

\begin{table}[htbp]
\centering
\caption{Outward bounds on rank-one costs. The last column uses
\(a_0=4S-1,\ b_0=8S^2-4S-d\) from \eqref{eq:cubic}.}
\label{tab:small}
\begin{tabular}{ccl}
\toprule
\(n\)&Interval containing \(d_n\)&Additional check\\
\midrule
2 & \((60.737,60.739)\)& \(b_0>56\)\\
3 & \((797.79,797.80)\)& \(b_0>340\)\\
4 & \((6070.65,6070.66)\)& \(b_0>0\)\\
5 & \((34081.68,34081.69)\)& \(b_0>0\)\\
6 & \((156630.18,156630.19)\)& \(4a_0d-b_0^2>181453280\)\\
7 & \((623057.4821549,623057.4821550)\)& \(J_0(36)<-1569000\)\\
8 & \((2219439,2219440)\)& \(d_8>2219100\)\\
\bottomrule
\end{tabular}
\end{table}

\subsection{Orders nine through 195}

The file \texttt{range\_seeds.jsonl} has one record for each
\(8\le n\le195\). We give the inequalities checked by
\texttt{verify\_range.py}, so that the records can be verified
independently. Array indices in the file start at zero.
For every record the positive integers in \texttt{roots} give
\(t_i\) on division by \(10^{36}\). Write \(\bar h_i=t_i^2\),
\(\bar s_i=\log\bar h_i\). A bar on any other scalar expression
means its evaluation at these nodes. The last node is one and
\(\bar h_i/\bar h_{i+1}>1.004\).

\emph{Localizing the minimizer.}
Use \(\rho=10^{-11}\). On the ball
\(\norm{s-\bar s}_2\le\rho\) in the free coordinates, all log gaps
are greater than \(0.003\). The formula for \(\ell_i'\) in
\eqref{eq:ell} shows that the log of every \(T_{ij}\), including
the entries of the matrix after one deletion, changes by less than
\(3\cdot10^{-6}\). Indeed the change is at most
\[
 \big(4(n-1)/0.003+4\big)\rho .
\]
The changes in the logarithms of \(C_{ij}\) and \(g_i\) for \(i<n\)
are also less than \(3\cdot10^{-6}\). For the former use the
logarithmic derivative of \(K_0\). For the latter use the positive
sum defining \(g_i\), with \(h_i-1>0.003\) and
\(\abs{\log(S/\bar S)}\le\rho\).

In this ball the Hessian is bounded below by
\((2/(2n-1))\min_i\bar T_{ii}\) times the identity, by
\eqref{eq:hess} and \(T_{ii}>\bar T_{ii}/2\). The first strict
check on each record is
\begin{equation}\label{eq:check1}
 (2n-1)\sum_{i<n}\abs{\partial_{s_i}\mathcal D(\bar s)}
   <2\rho\min_i\bar T_{ii}.
\end{equation}
Thus the radial derivative is strictly positive on the sphere,
and by convexity the true minimizer lies inside.
In the row for \(n=8\) the tangent bound
\(d_8\ge\overline{\mathcal D}-\rho\sum_{i<8}
  \abs{\partial_{s_i}\mathcal D(\bar s)}\)
alone already exceeds \(2219439\).

\emph{Testing the two inequalities.}
For \(9\le n\le195\), omit the index specified by \texttt{omit}.
The remaining lists use their inherited order. Divide
\texttt{weights} by \(10^{18}\) to get positive numbers \(p_i\)
whose sum is at most one. The vector \(v\) has strictly positive entries, all equal to one except at
\texttt{shift}, where it equals \texttt{factor} divided by \(10^8\).
Use \texttt{test} as the vector \(a\), inserting zero at the omitted
index. It is nonnegative and has last entry zero. At the center
check the following two strict inequalities, with the first
understood componentwise.
\begin{equation}\label{eq:check2}
 \begin{aligned}
 \overline{\mathcal D}\,p_i v_i
    &>1.0001\,(\bar T'v)_i,\\
 \overline{\mathcal D}\,a^t\bar C a
    &>1.0001\sum_{i\in I_0,\ i<n}\bar g_i a_i^2/p_i .
 \end{aligned}
\end{equation}
The minimum excess ratios over one, rounded down in parts per
million, are at least \(969\) and \(19737\), respectively.
All sums used here are nonnegative. The logarithmic variation bounds
cost at most a factor \(\exp(9\cdot10^{-6})<1.0001\) in either
comparison, since \(\mathcal D\) is a sum of the \(T_{ij}\).
At the true nodes one can increase the \(p_i\) to sum to one.
The first strict inequality gives \eqref{eq:feas} by strict
diagonal dominance after congruence with \(\diag(v_i)\).
The second gives \eqref{eq:criterion}.

For clarity, the verifier bounds each \(L_i\) at the trial point
by truncating the positive rational product to \(45\) decimal
places and adding one unit in the last place for the upper bound.
Using \(H_0=10^{72}\), it stores the nodes in units of \(1/H_0\)
and the entries of \(T\) in units of \(1/H_0^2\).
It rounds outwards before summing in \eqref{eq:grad}, and reverses
bounds for negative coefficients. The omitted factors in
\eqref{eq:omit} are rounded up at \(45\) places.
The last quadratic comparison uses lower and upper integer sums
at scale \(10^{30}\) after dividing through by the lower bound on
\(\overline{\mathcal D}\). No logarithm or irrational number
needs to be evaluated by the verifier.

There is a second way to check the delicate localization step.
Put \(D_i=h_i^{3/2}L_i\). By cancelling the simple pole in
\eqref{eq:F} at \(h_i\),
\[
 \frac{h_i R'(h_i)}{\omega_i}
  =-\frac12+\sum_{j\ne i}\frac{2h_i h_j}{h_i^2-h_j^2}
     +\sum_{j\ne i}\frac{h_iD_j}{(h_i-h_j)D_i}.
\]
Since \(c_i\omega_i=2\mu_i\), multiplying the difference
between \(1/2\) and this expression by \(2\mu_i\) gives the
same derivative by \eqref{eq:stat}. The separate verifier
\texttt{interpolation\_check.py} uses this identity and
rechecks the two tests through order 195.

\begin{proof}[Completion of Theorem~\ref{thm:transition}]
The width argument in Section~\ref{sec:high} and the first part
of the present section give \eqref{eq:low}. At rank two use
Proposition~\ref{prop:78} for orders seven and eight. The finite
checks for \(9\le n\le195\) imply the hypotheses of
Proposition~\ref{prop:scalar-test}. Proposition~\ref{prop:large}
covers all remaining orders. Thus for every \(n\ge7\) there is a
positive update of rank two in dimension \(2n-1\), at unit cost,
whose entire output spectrum lies strictly above \(C_n\).

Take \(p\) copies of this update and \(r-2p\) standard positive
updates of order \(n-1\) at unit cost. The latter have least
output eigenvalue \(C_{n-1}>C_n\). The direct sum has rank \(r\)
and order \(p(2n-1)+(r-2p)(n-1)=r(n-1)+p\).
This proves \eqref{eq:high}.
\end{proof}

\section{Further questions}
At the seventh group, how large is \(C_{2,7,1}\)?
The rank-two construction proves a strict increase
and leaves the exact maximum undetermined. For \(n\ge7\) and \(r\ge2\), the
indices with \(p>r/2\) also require a separate analysis. A
particularly simple question is whether \(C_{2,n,2}=C_n\)
continues to hold. For general contractions even the value of
\(T_2\) remains to be determined. The equivalent in
\eqref{eq:pref} applies to rank one with \(X=I\).

\subsection*{Verification files}
The supplementary directory \texttt{anc/} contains the programs,
integer data and reference outputs used in Section~\ref{sec:finite}.
See \texttt{anc/README.txt} for instructions and \texttt{anc/replay.txt}
for the run log. The program \texttt{anc/check\_rank68.py} checks
the two opening comparisons using the cost bounds in
Section~\ref{sec:finite} and the rational tests in Proposition~\ref{prop:78}.

\clearpage
\subsection*{Research direction, AI assistance and human review}
Rui Hao directed the research project and selected its scope for the Complex Geometry of Integers series. He approved the opening comparison in dimension thirteen, the million-dimensional approximation example and the inclusion of the verification programs and logs.

OpenAI's ChatGPT and Codex assisted with mathematical development, including the two rank-two constructions, the coupling argument and the proof of the transition at the seventh group. They also assisted with proof review, comparison with prior work, verification software and preparation of the manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\textit{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.

\end{document}